\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdfstartview=FitH}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\code}[1]{\texttt{#1}}
\allowdisplaybreaks[2]
\protected\def\papersubtitle{\normalfont\itshape An Impossibility Theorem for Predicting the Logistic Map at Finite Precision}
\title[Von Neumann's Doubling Estimate and Optimal Prediction]{John von Neumann's Doubling Estimate Can Fail\\ by an Arbitrarily Large Factor\\ Even with Optimal Prediction\\[5pt]{\papersubtitle}}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\quad\textnormal{DOI }\href{https://doi.org/10.5281/zenodo.25764375}{10.5281/zenodo.25764375}}

\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\risk}{\mathcal R}
\edef\archivefile{\detokenize{John_von_Neumanns_Doubling_Estimate_Can_Fail_by_an_Arbitrarily_Large_Factor_Even_with_Optimal_Prediction.zip}}
\IfFileExists{\archivefile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archivefile} >>} file {\archivefile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\archivefile) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\archivefile) \effile\space 0 R] >> }}{}
\begin{document}
\begin{abstract}
In 1951, John von Neumann estimated that errors in the logistic map double on average at each step. His uniform average of the absolute derivative is exact, and the geometric mean under the invariant law also doubles. We prove an impossibility theorem for mean absolute prediction error under that law. Given a single observation rounded to grid spacing $h$, no algorithm can keep its error within any fixed multiple of the doubling benchmark $2^kh/4$ as $k\to\infty$ and $2^kh\to0$. Even with exact arithmetic, the optimal error on the grids $h=4^{-k}$ exceeds the benchmark by a factor growing linearly in $k$, with slope $4\log 2/\pi^2$. We determine the sharp leading term for general grids in this regime. Exact iteration of the rounded input attains it, and repeated deterministic rounding has the same order without any independence assumption. At ten decimal places the largest ratios in our sample were $5.7$ for initial rounding alone and $7.8$ for repeated rounding, both at step~18. By step~33 they fell to $1.10$ and $1.34$. Lean~4 verifies all three theorems. The numerical calculations are separate.
\end{abstract}
\maketitle

\section{The two averages}

John von Neumann's 1951 discussion of random digits considers a proposal of Stanis{\l}aw Ulam to iterate $f(x)=4x(1-x)$. The published account, summarized by George E.~Forsythe, argues from the average of $|f'|$ over the unit interval that \textquotedblleft any error will be amplified on the average by approximately two\textquotedblright{} \cite[p.~37, left column]{vn}. It uses about 33 steps as a guide to the loss of ten decimal digits. What can any algorithm recover from the rounded starting value? Theorem~\ref{main} determines the least mean absolute error to leading order. Theorem~\ref{witness} shows why even an optimal algorithm cannot guarantee a fixed multiple of the estimate obtained by doubling a nominal cell error.

Write $F_k=f^{\circ k}$, $m=2^k$, and set
\begin{equation}\label{phase}
 X(t)=\frac{1-\cos t}{2},\qquad x=X(t),\quad t\ \text{uniform on }[0,\pi].
\end{equation}
This is the law $\mu$ obtained from the squared sine of a uniform phase in \cite{vn}. Both the original printing (p.~37) and the collected edition (p.~769) give the density with prefactor $1/(2\pi)$, which gives total mass $1/2$. Since $X'(t)=\sqrt{X(t)(1-X(t))}$ in the open interval, the normalized density is $1/(\pi\sqrt{x(1-x)})$. Neither printing identifies who introduced the factor.

\begin{theorem}\label{means}
For every integer $k\ge0$,
\begin{align}
 \int_0^1 |F_k'(x)|\dd x
  &=\exp\!\left(\int\log |F_k'|\dd\mu\right)=m,\label{same}\\
 \abs{\frac{1}{m}\int |F_k'|\dd\mu-\frac4{\pi^2}\log m}&\le20.\label{growth}
\end{align}
For one step, the arithmetic mean of $|f^\prime|$ under the invariant law $\mu$ equals $8/\pi$.
\end{theorem}

The uniform calculation in \cite{vn} is correct on its own terms. Applying it to the distribution in the preceding paragraph changes the answer. Theorem~\ref{main} shows how this discrepancy survives when the first error has a prescribed finite scale.

\section{Prediction from one rounded observation}

Let $N$ be a positive integer, $h=1/N$, and let $Q$ round to the nearest point of $\{0,h,\ldots,1\}$, with any fixed rule at ties. For an arbitrary real-valued function $p$ of this single observation define
\[
 \risk(p)=\E_\mu\abs{F_k(x)-p(Q(x))},\qquad
 p_{\rm step}=(Q\circ f)^{\circ k}.
\]
Both $p_{\rm step}$ and exact iteration $F_k$ act on the same rounded input. Put
\[
 b=mh,\quad a=\max\{1/m,b\},\quad L=\log(1/a),\qquad M=bL/\pi^2 .
\]
All logarithms are natural.

\begin{theorem}\label{main}
If $k\ge1$ and $b\le1$, then
\begin{align}
 M-400000b &\le \inf_p\risk(p)\le\risk(F_k)\le M+400000b,\label{optimal}\\
 M-400000b &\le \risk(p_{\rm step})\le192e^3 b(4+L).\label{step}
\end{align}
In particular, as $m\to\infty$ and $mh\to0$, both the infimum and the error of $F_k$ equal $M+O(b)$, and $\risk(p_{\rm step})=\Theta(bL)$.
\end{theorem}

To turn the heuristic into a finite-precision benchmark, we use the mean distance $h/4$ to the center of a uniformly occupied cell of width $h$ and put $\mathcal B_k=2^kh/4$. This is a convention for comparison. The 1951 account specifies neither a grid nor a universal error inequality. The actual cells under $\mu$ need not be uniformly occupied.

\begin{theorem}[Impossibility of a constant-factor guarantee]\label{witness}
Let $N_k$ be positive integers, $h_k=1/N_k$ and $b_k=2^kh_k$. Suppose $b_k\to0$ as $k\to\infty$. Write $\mathcal B_k=b_k/4$, $a_k=\max\{2^{-k},b_k\}$ and $L_k=\log(1/a_k)$.

\smallskip\noindent\textup{(a)} For every $C>0$ there is a $K$ such that for all $k>K$, every nearest-grid rule $Q$ of spacing $h_k$ and every forecast $p$ based only on $Q(x)$ satisfy
\[
 \E_\mu\abs{F_k(x)-p(Q(x))}>C\,\mathcal B_k.
\]
For every $k\ge1$ with $b_k\le1$, the optimal error satisfies, uniformly in the tie rule,
\[
 \abs{\frac{\inf_p\risk(p)}{\mathcal B_k}-\frac{4L_k}{\pi^2}}\le 1\,600\,000.
\]

\noindent\textup{(b)} On the grids $N_k=4^k$ we have
\[
 \frac{\inf_p\risk(p)}{\mathcal B_k}=\frac{4\log 2}{\pi^2}\,k+O(1).
\]
Thus even with ties rounded upward, for every $C>0$ and every horizon $K$ there is a $k>K$ at which every forecast exceeds $C\,\mathcal B_k$ in mean absolute error.
\end{theorem}
\begin{proof}
Divide \eqref{optimal} by $\mathcal B_k=b_k/4$ to obtain the bound in \textup{(a)}. Since $2^{-k}$ and $b_k$ tend to zero, $L_k\to\infty$. Choose $K$ so that $b_k\le1$ and $4L_k/\pi^2-1\,600\,000>C$ for all $k>K$. This choice is independent of $Q$ and $p$. For \textup{(b)}, $a_k=b_k=2^{-k}$ gives $L_k=k\log 2$.
\end{proof}

A predictor may depend on $k$, the grid and the entire input law. Even the best such choice loses the stated factor. The absolute error can still tend to zero. For example, on $N_k=4^k$ the optimal error has order $k2^{-k}$.

The lower bound in \eqref{optimal} becomes positive only for $L>400\,000\pi^2$. Since $L\le k\log 2$ and $L\le\tfrac12\log N$, this requires at least $5\,695\,532$ iterations and, on a decimal grid $N=10^d$, at least $3\,429\,052$ decimal places. Section~\ref{examples} examines practical sizes by direct calculation.

\section{Infinitesimal amplification}

\begin{proof}[Proof of Theorem~\ref{means}]
We have $f(X(t))=X(2t)$ and hence $F_k(X(t))=X(mt)$. Differentiation gives
\begin{equation}\label{jac}
 |F_k'(X(t))|/m=|\sin(mt)|/\sin t,\qquad 0<t<\pi.
\end{equation}
For Lebesgue measure the Jacobian $\sin t/2$ cancels the denominator, and $\int_0^\pi|\sin(mt)|\dd t=2$. Under $\mu$ the logarithms of the absolute sine factors have the same integral by periodicity. They are integrable by reflection and the bound $\sin t\ge t/2$ on $[0,\pi/2]$. Zeros form a null set. This proves \eqref{same}. For $k=1$ integrate $4|\cos t|$ against $\dd t/\pi$.

Here is a quantitative proof of \eqref{growth} that also supplies the primitive used for finite errors. Set $H=\pi/2$ and, for $a>0$, put
\begin{align*}
 S(y)&=\int_0^y (|\sin s|-2/\pi)\dd s,\\
 P(t)&=\frac2\pi\log(t+a)+\frac{S(mt)}{m(t+a)},\\
 D(t)=P'(t)&=\frac{|\sin(mt)|}{t+a}-\frac{S(mt)}{m(t+a)^2}.
\end{align*}
The function $S$ is $\pi$-periodic and $|S|\le4$. Take $a=1/m$ for this paragraph. For $0<t<H$,
\[
 \abs{\frac{|\sin(mt)|}{\sin t}-D(t)}\le 2+\frac{8a}{(t+a)^2}.
\]
Indeed, $0\le t-\sin t\le t^2$, $\sin t\ge t/2$ and $|\sin(mt)|(t+a)\le2t$. These bound the contributions of $t-\sin t$ and $a$ when subtracting the reciprocals. The term containing $S$ costs at most $4a/(t+a)^2$. The integrated error is at most $2H+8$. The difference between $P(H)-P(0)$ and $(2/\pi)\log m$ is at most 6. Reflection about $H$ and $2/\pi\le1$ give \eqref{growth}.
\end{proof}

\section{The sharp prediction bound}

We work on $[0,H]$ with unnormalized angular length. Reflection gives the other half since $X(\pi-t)=1-X(t)$ and $F_k(1-x)=F_k(x)$ for $k\ge1$. Reflection also preserves the grid. The predictor at the reflected grid point can be arbitrary.

Return to $a=\max\{1/m,mh\}$. Thus $ma\ge1$, $mh\le a$, $h\le a^2$ and $b/a=\min(1,m^2h)$. Retain $P,D$ with this value of $a$ and define
\[
 B(t)=\tfrac b4P(t),\qquad E(t)=t-\frac a{t+a},\qquad R(t)=10^5 bE(t).
\]
For one angular cell $[u,v]$ write $\delta=v-u$ and $\Delta B=B(v)-B(u)$, with analogous notation for other functions. Let $q$ be its grid value and put
\[
 C(p)=\int_u^v |X(mt)-p|\dd t .
\]
Here $p$ denotes a constant. Apart from an allowance $100b$ on the last cell of the half interval, the cell estimates are
\begin{equation}\label{cell}
 \Delta B-\Delta R\le C(p),\qquad C(F_k(q))\le\Delta B+\Delta R .
\end{equation}

\subsection*{Full cells away from zero}
Assume $u\ge a$ and $X(v)-X(u)=h$. Put $y=X^{-1}(q)$, so $2X(y)=X(u)+X(v)$. Take $z\in(u,v)$ with $\Delta P=D(z)\delta$. Write $s=|\sin(mz)|$ and $c=(u+v)/2$. The mean value theorem and the Lipschitz constant one of sine give, for $t,t'$ in the cell,
\[
 \abs{|X(mt)-X(mt')|-\tfrac{ms}{2}|t-t'|}\le m^2\delta^2.
\]
Pair $t$ with $2c-t$. The triangle inequality and $\int_u^v|t-c|\dd t=\delta^2/4$ give $C(p)\ge ms\delta^2/8-m^2\delta^3$ for every constant. Taking $t'=y$ gives
\[
 C(F_k(q))\le ms\delta^2/8+3m^2\delta^3 .
\]
For this last inequality we used $|y-c|\le2m\delta^2$. Indeed, the equal increments of $X$ on $[u,y]$ and $[y,v]$ give $(\sin \xi)(y-u)=(\sin\eta)(v-y)$ for intermediate points. Thus $|y-c|\sin\xi\le\delta^2$, while $\sin\xi\ge u/2\ge1/(2m)$.

Since $X'(t)\ge t/4$, using just the right half of the cell gives $\delta v\le16h$ and hence $\delta\le4a$. For $d=z+a$ one obtains
\begin{equation}\label{width}
 \delta d\le32h,\qquad |\delta d-2h|\le\delta(14a+2d^2).
\end{equation}
For the second bound use $2h=\delta\sin\xi$ at a point in the cell, $|z-\xi|\le\delta$ and $z-\sin z\le z^2$. In particular $|d-\sin\xi|\le a+z^2+\delta$.

The comparison with the potential is now
\begin{align*}
 \abs{\frac{ms\delta^2}{8}-\Delta B}
 &\le \frac{m\delta}{8d}|\delta d-2h|+\frac{h\delta}{d^2},\\
 \abs{\frac{ms\delta^2}{8}-\Delta B}+3m^2\delta^3
 &\le 10^4 b\delta(1+a/d^2)\le\Delta R .
\end{align*}
For the middle bound use \eqref{width}, $ma\ge1$ and $m\delta^2d^2\le1024mh^2\le1024ah$. For the last bound use $(u+a)(v+a)\le5d^2$ in $\Delta E=\delta(1+a/((u+a)(v+a)))$. This proves \eqref{cell} on the full cells under consideration.

\subsection*{The endpoints}
Every cell, including a clipped one, satisfies $\delta v\le16h$, $\delta\le4a$. The global Lipschitz constant $4$ of $f$ and the unit range give $C(F_k(q))\le\delta b/a$. The formula for $D$ gives $|\Delta B|\le2b\delta/a$. When $u\le a$, the product $(u+a)(v+a)$ is at most $12a^2$, so $\Delta R$ absorbs both bounds. On a final clipped cell with $v=H$ we use $\delta\le16h\le16a$ instead. Here $100b$ covers the sum of the two bounds. Values on cell boundaries do not affect the integrals.

\subsection*{Summation}
The two potentials telescope separately. We have $E(H)-E(0)\le3$ and
\[
 \abs{B(H)-B(0)-\frac{bL}{2\pi}}\le\frac{6b}{4}.
\]
The latter follows from $S(0)=0$, $|S|\le4$, $m(H+a)\ge1$ and $1\le H+a\le3$. Adding the two half intervals and dividing by $\pi$ proves \eqref{optimal}. The lower bound uses only the observation available to the predictor. In particular it applies to $p_{\rm step}$. As $m\to\infty$ and $mh\to0$, we have $a\to0$ and $L\to\infty$. The relative errors in the two approximations by $M$ in \eqref{optimal} are at most $400000\pi^2/L$ for $L>0$.

\section{Repeated rounding}

The angular update is $U(t)=2\min(t,\pi-t)$ on $[0,\pi]$. It preserves uniform measure by the two linear substitutions on its half intervals. Write $r(t)=\min(t,\pi-t)$. We compare the exact angle $s_j=U^{\circ j}(t)$ with the angle $z_j=X^{-1}(p_j(Q(X(t))))$, where $p_j=(Q\circ f)^{\circ j}$. Define
\[
 D_j=|s_j-z_j|,\quad Z_j=\min\{D_j/2^j,h/a\},\quad
 \varepsilon_j=(3/4)^j,\quad \rho_j=(2/3)^j.
\]
We claim, with $Z_{-1}=0$, that
\begin{equation}\label{rec}
 Z_j\le(1+\varepsilon_j)Z_{j-1}
      +\frac{64h\rho_j}{r(s_j)+a\rho_j}.
\end{equation}

For $j\ge1$ put $t'=U(z_{j-1})$, $d=2D_{j-1}$, and for $j=0$ put $t'=t$, $d=0$. In either case $|s_j-t'|\le d$. Put $e=|t'-z_j|$. The cosine difference identity gives
\[
 e\big(r(t')+r(z_j)+e\big)\le32|X(t')-X(z_j)|\le16h .
\]
Indeed, the distance of the midpoint from the nearer endpoint is at least both $(r(t')+r(z_j))/2$ and $e/2$. Apply $\sin u\ge r(u)/2$ at the midpoint and $\sin(e/2)\ge e/4$.

If $d/2^j\ge h/a$, \eqref{rec} follows from the cap. Otherwise suppose $w=Z_j-(1+\varepsilon_j)d/2^j>0$. Then $2^jw+\varepsilon_jd\le e$. Also
$\varepsilon_jr(s_j)\le r(t')+e$. Multiplication yields $2^j\varepsilon_j w r(s_j)\le16h$. Since $2^j\varepsilon_j\rho_j=1$ and $w\le h/a$, we get $w(r(s_j)+a\rho_j)\le17h\rho_j$, which suffices for \eqref{rec}.

The weights $W_j=\exp(3\varepsilon_j)$ satisfy $1\le W_j\le e^3$ and $W_j(1+\varepsilon_j)\le W_{j-1}$ for $j\ge1$. Multiply \eqref{rec} by $W_j$ and sum. Invariance gives, for every $j$,
\[
 \int_0^\pi \frac{\rho_j\dd t}{r(s_j)+a\rho_j}
 =2\rho_j\log\frac{H+a\rho_j}{a\rho_j}
 \le2\rho_j(2+L+j).
\]
The sum through any $k$ is at most $6(4+L)$. Finally the ordinary error is at most $D_k/2$ by the Lipschitz bound on $X$. Starting with error at most $h/2$, the recurrence $e_{j+1}\le4e_j+h/2$ also bounds it by $m^2h$. Together with the unit range this gives an upper bound $m Z_k$. Division by $\pi\ge2$ now proves \eqref{step}. The argument has used no independence assumption.

\section{What happens at ordinary precision?}\label{examples}

In Theorem~\ref{witness}, precision increases with the horizon. For fixed $h$, the benchmark grows while the error of a prediction in $[0,1]$ is at most one. The experiments below distinguish these questions. All tabulated quantities are numerical approximations. None enters a proof.

\subsection*{Can a better predictor remove the discrepancy?}
For a given rounding cell, the optimal absolute-error prediction is a conditional median of the future state. Indeed, moving a forecast to the right by a small distance decreases loss on its right and increases loss on its left. More precisely, the right and left derivatives of expected loss at $p$ are $2\Pr(Y\le p)-1$ and $2\Pr(Y<p)-1$, respectively, for a bounded target $Y$. Their signs bracket zero at a median.

For a cell with angular endpoints $u,v$, take $s=mt$ uniform on $[mu,mv]$. We bisect $z\in[0,\pi]$ until half the interval has $\cos s\ge\cos z$. The forecast is $(1-\cos z)/2$. For this and the other forecasts we integrate $|\cos s-\cos z|$ by splitting each period at its crossings. Table~\ref{small} includes clipped cells. At $N=4096$ the largest observed value of $|\inf_p\risk(p)-M|/b$ over $1\le k\le12$ was $0.254$ to three decimals. At $N=65536$ the corresponding maximum over $1\le k\le16$ was $0.253$. These values describe the grids tested and provide no uniform bound.

\begin{table}[ht]
\caption{Mean absolute error divided by $2^kh/4$ under the invariant law. Each entry uses all $N+1$ cells.}\label{small}
\centering\small
\begin{tabular}{rrrrr}
\toprule
$N$ & $k$ & Optimal & Round once & Round every step\\
\midrule
4096 &  6 & 2.258 & 2.411 & 2.940\\
4096 &  8 & 2.138 & 2.378 & 3.067\\
4096 & 12 & 0.898 & 1.039 & 1.249\\
\addlinespace
65536 &  6 & 2.563 & 2.604 & 3.180\\
65536 &  9 & 2.900 & 3.177 & 4.049\\
65536 & 14 & 1.481 & 1.605 & 2.136\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Ten decimal places and the 33-step estimate}
Table~\ref{large} compares uniform and invariant starts at the same absolute spacing. At $h=10^{-10}$ and $k=18$, repeated rounding under the invariant law gives about $7.8$ times the benchmark. By step 33 this has fallen to $1.34$. The once-rounded ratio then equals about $1.10$. The comparison leaves the historical estimate of the time scale for losing ten digits quite plausible.

\begin{table}[ht]
\caption{Estimated mean absolute error divided by $2^kh/4$. Each pair of columns compares initial rounding alone with rounding at every step, including the initial observation.}\label{large}
\centering\small
\begin{tabular}{rrrrrr}
\toprule
& & \multicolumn{2}{c}{Uniform state} & \multicolumn{2}{c}{Invariant state}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
$h$ & $k$ & Once & Every step & Once & Every step\\
\midrule
$2^{-32}$ & 10 & 1.00 & 2.52 & 3.81 & 4.93\\
$2^{-32}$ & 16 & 1.00 & 3.55 & 5.22 & 7.13\\
$2^{-32}$ & 20 & 1.00 & 3.61 & 4.41 & 6.41\\
\addlinespace
$10^{-10}$ & 10 & 1.00 & 2.53 & 3.80 & 4.94\\
$10^{-10}$ & 18 & 1.00 & 3.83 & 5.67 & 7.80\\
$10^{-10}$ & 19 & 1.00 & 3.96 & 5.04 & 7.27\\
$10^{-10}$ & 25 & 1.00 & 2.88 & 3.36 & 4.82\\
$10^{-10}$ & 33 & 0.87 & 1.21 & 1.10 & 1.34\\
\bottomrule
\end{tabular}
\end{table}

We used 16 independently seeded stratified samples of $2^{18}$ angles per grid. By reflection we integrate over $[0,\pi/2]$ with densities $\sin t$ and $2/\pi$, respectively. We split this interval into 64 equal parts, sampling each half of each part uniformly in $\log(d+\sqrt h)$, where $d$ is distance to the nearer end of that part. We include the change-of-variable weight. This puts extra samples near angles whose orbits reach the endpoints early. The largest estimated standard error of the displayed sample means was below $0.012$. The last digit can vary with the sample. All three experiments round ties upward and update the integer index by
\[
 i\longmapsto\left\lfloor 4i(N-i)/N+1/2\right\rfloor .
\]
Integer updates are exact. Angles, integrals and sample averages use floating-point arithmetic.

\subsection*{How much does each extra step add?}
On $N=4^k$ put $A_k=\risk(F_k)/\mathcal B_k$ and $S_k=\risk(p_{\rm step})/\mathcal B_k$. Write $U_k$ for the analogous repeated-rounding ratio under a uniform start. Unlike Table~\ref{large}, each new row quadruples $N$. Define $\Delta S_k=S_k-S_{k-1}$ and similarly for $U_k$.

For $2\le k\le15$ we integrated over every cell, using reflection to pair the two halves of the interval. At $k=15$ this accounts for $1\,073\,741\,825$ cells. We computed the rounded orbit with 128-bit integer intermediates. For a constant forecast $y$ on one cell, put $s=mt$ and $c=1-2y$. Since $N=m^2$, dividing the mean errors by $\mathcal B_k=1/(4m)$ multiplies them by $4m$. After reflection to $0\le t\le\pi/2$, the integrands in $s$ for these normalized ratios under the invariant and uniform laws are
\[
  \frac4\pi|\cos s-c|\quad\text{and}\quad
  2\sin(s/m)|\cos s-c|,
\]
respectively. We split at turning points and crossings of $\cos s=c$ and evaluated the resulting antiderivatives in extended precision. We checked the results with a second formula centered on each segment, evaluated in double precision. The largest difference between the reported numerical outputs was below $10^{-8}$. The comparison gives no rigorous error bound.

\begin{table}[ht]
\caption{Mean absolute errors divided by $\mathcal B_k$ on $N=4^k$. The first two columns of errors use the invariant start, the third the uniform start. Increments use unrounded results from consecutive grids.}\label{increments}
\centering\small
\begin{tabular}{rrrrrrr}
\toprule
$k$ & $A_k$ & $S_k$ & $U_k$ & $S_k/A_k$ & $\Delta S_k$ & $\Delta U_k$\\
\midrule
8 & 2.9725 & 3.7578 & 2.0848 & 1.2642 & 0.4113 & 0.1749\\
9 & 3.2534 & 4.1751 & 2.2642 & 1.2833 & 0.4173 & 0.1793\\
10 & 3.5343 & 4.5922 & 2.4437 & 1.2993 & 0.4171 & 0.1795\\
11 & 3.8153 & 5.0138 & 2.6262 & 1.3141 & 0.4216 & 0.1825\\
12 & 4.0962 & 5.4349 & 2.8093 & 1.3268 & 0.4211 & 0.1831\\
13 & 4.3771 & 5.8588 & 2.9943 & 1.3385 & 0.4239 & 0.1850\\
14 & 4.6580 & 6.2824 & 3.1792 & 1.3487 & 0.4236 & 0.1848\\
15 & 4.9389 & 6.7071 & 3.3653 & 1.3580 & 0.4247 & 0.1862\\
\bottomrule
\end{tabular}
\end{table}

\section{Interpretation and open questions}

Why does the average acquire a logarithm? Initial states near $0$ and $1$ occupy little space on the state axis but carry appreciable invariant mass. In angle coordinates the normalized derivative in \eqref{jac} has a reciprocal distance factor. The numerator limits this effect below angular scale $1/m$. A fixed grid introduces a second cutoff. A cell at angular distance $r$ from an endpoint has angular width of order $h/r$ away from the first cell, so the phase variation reaches order one at $r$ of order $mh$. The larger cutoff determines $L$. The change at $m=h^{-1/2}$ concerns the logarithm, not necessarily the location of a maximum of the error.

The grid determines how much of this effect survives. In an idealized relative-precision model with local spacing proportional to $x$, the spacing near zero shrinks quadratically in the angle. Division by $X'(t)$ then leaves an angular width proportional to $t$ near zero, removing the reciprocal singularity there. Near one, spacing proportional to $x$ stays bounded away from zero at fixed precision. The same argument gives no such cancellation at that end. A floating-point implementation with a finite exponent range needs a separate analysis.

\subsection*{What remains of the doubling estimate?}
Two is the correct exponential base even for the arithmetic mean of infinitesimal amplification. The factor multiplying $2^k$ is decisive for a constant-factor guarantee. Theorem~\ref{witness} concerns a single state observation under $\mu$. It does not decide the statistical quality of a long orbit after that orbit has departed from the exact trajectory.

\subsection*{What might determine the constant?}
Let $\gamma=4\log 2/\pi^2$. On $N=4^k$ Theorems~\ref{main} and~\ref{witness} give $A_k=\gamma k+O(1)$. If $S_k/A_k\to c$, then $S_k/k\to c\gamma$. This determines the limiting \emph{average} increment of $S_k$. Individual increments need not converge. For $c=3/2$ the predicted average would be $0.42138$. The last three increments in Table~\ref{increments} all exceed this value, but they fluctuate. At $k=15$ the ratio $S_k/A_k$ itself is only $1.3580$. The data alone cannot exclude $3/2$.

Here is a heuristic that gives a slightly larger value. Count both endpoints at time zero. At step $j\ge1$, count new visits near one, treating visits near zero as continuations of earlier visits to either endpoint. Indeed, $f$ sends both endpoints to zero. By symmetry and invariance the two ends have equal mass at each step, and a perturbation introduced at step $j$ has $j$ fewer doublings. Adding these contributions as if they were separate gives the multiplier $1+\tfrac12\sum_{j\ge1}2^{-j}=3/2$.

During a visit near an endpoint, the derivative has magnitude close to four. To model later roundings in grid units at the start of the visit, take independent variables $V_j$ uniform on $[-1/2,1/2]$ and put $W=\sum_{j\ge1}4^{-j}V_j$. Since $|W|\le1/6$, conditioning on $W$ gives
\[
 \frac{\E|V_0+W|}{\E|V_0|}
 =1+4\E W^2=1+\frac{4}{12}\sum_{j\ge1}16^{-j}=\frac{46}{45}.
\]
At a grid point a distance $x$ from the nearer endpoint, $4x$ is already on the grid. When $4x^2=o(h)$, the next rounding contributes much less than a full grid unit. Since $x$ is of order $r^2$ at angular distance $r$, the transition is at $r$ of order $h^{1/4}$. For $h=4^{-k}$ this divides the logarithmic range $[2^{-k},1]$ in half. Using the correction only on the upper half predicts
\[
 c\ \approx\ \frac32\left(\frac12+\frac12\frac{46}{45}\right)
 =\frac{91}{60}\simeq1.517,\qquad c\gamma\ \approx\ 0.42606 .
\]
For $h=o(2^{-4k})$ the model applies the correction throughout that range and gives $23/15$. The deterministic errors need not be independent, and contributions from different visits can cancel. Neither constant, nor the existence or grid dependence of the limit, is proved.

\subsection*{Uniform starting points}
For a uniform start, rounding only once stays close to the benchmark over much of Table~\ref{large}. Repeated rounding reaches nearly four times the benchmark at step~19 on the decimal grid. The identity $1-f(x)=(2x-1)^2$ explains one possible source of the discrepancy. A uniform initial point can enter a thin layer near one, where a fresh rounding error produces a large angular perturbation.

The last three increments of $U_k$ in Table~\ref{increments} are close to $0.185$. We conjecture that for half-up rounding on $N=4^k$ the uniform-start mean absolute error of repeated rounding is $\Theta(k2^{-k})$. The upper bound follows from Theorem~\ref{main} since $\dd x=\pi\sqrt{x(1-x)}\,\dd\mu\le(\pi/2)\,\dd\mu$. The reverse comparison fails near the endpoints. A matching lower bound remains open here.

\subsection*{Relation to earlier work}
C.~Nicolis and G.~Nicolis \cite{nic} report analytic expressions for mean error and error probabilities over time, with applications including the logistic map. Their later account \cite[\S5.5.1, pp.~160--163, eqs.~(5.23), (5.26) and Fig.~5.12(a)]{nbook} averages the separation caused by an initial displacement over the invariant law and shows a departure from doubling for the logistic map. In our setting the observation is a grid index. We minimize over every possible assignment of a future state to that index, including assignments unrelated to iterating the map.

Kennel, Abarbanel and Sidorowich \cite[p.~9]{ken} noted the influence of rare large errors on arithmetic averages. Nicolis, Vannitsem and Royer \cite{nvr} examined mechanisms for rapid initial growth of mean errors in atmospheric prediction. These precedents make the distinction between typical and average growth important. We claim no priority for that distinction or for the derivative asymptotic.

Anteneodo's equation~(20) gives the logarithm of the sine ratio in \eqref{jac} \cite{ant}. The coefficient in \eqref{growth} is familiar from the $L^1$ calculation for trigonometric kernels \cite{leb}. Grassberger, Badii and Politi \cite{gbp} studied singularities in the scaling laws of invariant measures. For the centered observable in Defaveri and Smith \cite[eqs.~(68)--(71)]{ds}, the exponential moment at parameter $1/2$ is the mean absolute derivative divided by $2^k$. A factor proportional to $k$ disappears from the exponential rate after taking a logarithm and dividing by $k$.

Metzler, Bar-Yam and Kardar \cite{metz} consider information retained between finite-resolution observations of the logistic map. Oteo and Ros \cite{ot} study errors of double-precision trajectories. Spandl \cite{sp} relates the cost of computing accurate orbits to Lyapunov exponents. Angelidis et al.~\cite{angel} bound the error from approximating the starting angle. In our model the grid acts before conversion to an angle. In functional scalar quantization, Misra, Goyal and Varshney \cite{quant} use local sensitivity to estimate mean-square distortion for a prescribed function at high resolution. Here the function $F_k$ itself changes with the resolution. Our estimates concern absolute error and are uniform on both sides of $m=h^{-1/2}$. Plakhotnyk \cite[\S6]{pl} discusses the ambiguity of reversing the squared-sine transformation in the 1951 argument. The forward parametrization \eqref{phase} suffices throughout.

\section{Formal verification and reproducibility}
We used Lean~4.28.0 with Mathlib v4.28.0. The paper and Lean source archive share the Zenodo DOI \href{https://doi.org/10.5281/zenodo.25764375}{10.5281/zenodo.25764375}. The ZIP file is also attached to this PDF. It contains build instructions, the axiom reports, and the three numerical programs with their output. The analytic arguments use angular integration as the definition of expectation.

In namespace \code{Logistic}, \code{printed} checks both masses after angular substitution. Theorem~\ref{means} uses \code{Ad}, \code{meanOne}, \code{uniform}, \code{geometric} and \code{arithmetic}. The lemma \code{full} establishes integrability even for arbitrary predictors. It sums inequalities between differences of the same two potentials over successive cells. The theorem \code{standard} constructs a nearest-grid rule. Theorems \code{finite}, \code{sharp}, \code{repeated} and \code{predictionLimit} cover Theorem~\ref{main}. For repeated rounding the pointwise estimate \code{move} precedes integration over the exact orbit. For Theorem~\ref{witness}(a), \code{normalized} proves the uniform bound on the optimal ratio and \code{impossibility} proves that a single threshold works for all tie rules and predictors. For part~(b), \code{diagonal} bounds the remainder by $1\,600\,000$ and \code{unbounded} verifies the explicit assertion for upward ties.

All 120 named proofs report only \code{propext}, \code{Classical.choice} and \code{Quot.sound}. None uses \code{native\_decide}. The numerical experiments in Section~\ref{examples} and the heuristic and conjecture in Section~7 are separate from the formal results.

\smallskip\noindent\begin{minipage}{\linewidth}{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}\end{minipage}

\end{document}